\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb}
\usepackage{microtype,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}

\calclayout

\definecolor{inkblue}{RGB}{26,74,112}
\definecolor{ochre}{RGB}{151,69,22}
\definecolor{forest}{RGB}{34,108,68}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\MH}{\mathrm{MH}}
\newcommand{\MC}{\mathrm{MC}}
\newcommand{\Mag}{\operatorname{Mag}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Slist}{\mathbf{S}}
\newcommand{\glue}{\boldsymbol{\alpha}}
\newcommand{\cut}{\,\vert\,}
\newcommand{\D}{D}
\newcommand{\T}{\mathcal{T}}
\newcommand{\pt}{\ast}
\newcommand{\I}{[0,1]}
\newcommand{\sm}{\mathbin{\wedge}}
\newcommand{\shortref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}

\AtBeginDocument{\begingroup\setbox0=\hbox{\small $x_G$}\endgroup}

\title[Magnitude homotopy type and Whitney twists along edges]
  {Magnitude homotopy type is invariant\\
   under Whitney twists along edges}
\author[J. Koizumi]{Junnosuke Koizumi}
\date{}
\hypersetup{
  colorlinks,
  linkcolor=teal,
  citecolor=teal,
  urlcolor=teal,
  pdftitle={Magnitude homotopy type is invariant under Whitney twists along edges},
  pdfauthor={Junnosuke Koizumi},
  pdfsubject={Invariance of magnitude homotopy types under Whitney twists along edges},
  pdfkeywords={Magnitude homotopy type, Whitney twist, magnitude homology, sycamore twist}
}

\begin{document}

\begin{abstract}
We prove that a Whitney twist along an edge preserves the pointed magnitude
homotopy type of a finite simple graph at every length. It therefore preserves
magnitude homology with arbitrary coefficients, answering a question of
Hepworth and Willerton. We also exhibit a pair of $12$-vertex graphs related
by a sycamore twist along a triangle for which the rank of
$\mathrm{MH}_{3,5}(-;\mathbb{Z})$ changes from $14$ to $12$.
\end{abstract}

\maketitle
\enlargethispage{4pt}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Magnitude is a cardinality-like invariant of metric spaces introduced by
Leinster~\cite{L13} as an analogue of Euler characteristic for enriched
categories. When applied to a finite simple graph $Z$ endowed with its
shortest-path metric (all edges having length $1$), the magnitude $\Mag(Z)$
can be regarded both as a rational function in a formal variable $q$ and as a
formal power series in $\Z[[q]]$ \cite{L19}. Much like Euler characteristic,
graph magnitude is additive on disjoint unions, multiplicative on Cartesian
products, and obeys an inclusion--exclusion formula for certain unions of
graphs.

Observing that the coefficient of $q^\ell$ in $\Mag(Z)$ takes the form of an
alternating sum over tuples of vertices of total length $\ell$, Hepworth and
Willerton~\cite{HW} categorified graph magnitude by introducing \emph{magnitude
homology}. With integral coefficients, the graded Euler characteristic of
$\MH_{k,\ell}(Z;\Z)$ recovers $\Mag(Z)$ \cite[Theorem~8]{HW}. Leinster and
Shulman~\cite{LS} subsequently extended this theory to arbitrary metric spaces.
For each length $\ell \geq 0$, there is a pointed CW complex $\M_\ell(Z)$
whose reduced homology satisfies
$\widetilde{H}_k(\M_\ell(Z);A) \cong \MH_{k,\ell}(Z;A)$ for every abelian
group $A$.
This space, now called the \emph{magnitude homotopy type} of $Z$ at length
$\ell$, was constructed as the geometric realization of a pointed simplicial
set by Hepworth and Willerton~\cite[Definition~40 and Lemma~42]{HW},
approached geometrically for fixed endpoints by Asao and Izumihara~\cite{AI},
and studied systematically for general metric spaces via causal order
complexes and discrete Morse theory by Tajima and Yoshinaga~\cite{TY}.
Roughly speaking, $\M_\ell(Z)$ is built from simplices indexed by tuples of
vertices of length $\ell$, with any face that strictly decreases length
collapsed to the basepoint; we recall the precise definition in
Section~\ref{sec:tuples}.

A classical operation in graph theory is the \emph{Whitney twist}: given two
graphs $G$ and $H$, each with two distinguished vertices, one forms two graphs
by identifying the distinguished pairs in the two possible ways. By Whitney's
$2$-isomorphism theorem~\cite{W}, this operation preserves the cycle matroid
and hence the Tutte polynomial. Comparing magnitude with the Tutte polynomial, Leinster~\cite{L19} found that
the behavior depends on whether the gluing vertices are adjacent. If the two
gluing vertices are not adjacent, then a Whitney twist can change the magnitude
\cite[Example~4.16 and Proposition~5.1]{L19}, so magnitude is not a
specialization of the Tutte polynomial. If, however, the gluing vertices are
joined by an edge, then magnitude is always invariant
\cite[Theorem~5.2]{L19}.

To state this adjacent case symmetrically, let $G$ and $H$ be finite simple
undirected graphs, each with a chosen edge whose endpoints are labeled $0$ and
$1$. (If the edge is initially present in only one of the two graphs, adding it
to the other before gluing yields the same pair of glued graphs.) We form two
graphs $X$ and $Y$ by identifying the chosen edges in the two possible ways,
keeping a single copy of the common edge $K$ in each case:
\[
\begin{array}{c@{\qquad}cc}
 X & 0_G = 0_H, & 1_G = 1_H,\\
 Y & 0_G = 1_H, & 1_G = 0_H.
\end{array}
\]
We refer to the passage from $X$ to $Y$ as a \emph{Whitney twist along an
edge}.

Just as multiplicativity and inclusion--exclusion for magnitude lift to a
K\"unneth theorem and a Mayer--Vietoris sequence for magnitude homology
\cite{HW}, Hepworth and Willerton asked whether Leinster's invariance theorem
under Whitney twists with adjacent gluing vertices also lifts to an isomorphism
of magnitude homology groups \cite[\S1.5]{HW}. Roff~\cite{R} introduced a broader family
of twisted gluings called \emph{sycamore twists} (reviewed in
Section~\ref{sec:triangle}) and used magnitude chains to prove that
$\Mag(X)=\Mag(Y)$ for every sycamore twist \cite[Theorem~6.5]{R}. Tajima and
Yoshinaga~\cite{TY} extended Roff's result to metric spaces by applying
discrete Morse theory to $\M_\ell$: they constructed a dimension-preserving
bijection between the critical cells of $\M_\ell(X)$ and $\M_\ell(Y)$
\cite[Theorem~5.20]{TY}. While this recovers the equality of Euler
characteristics and hence of magnitudes, they noted that it remained open
whether a sycamore twist (or even a Whitney twist along an edge) preserves
magnitude homology or magnitude homotopy types \cite[Remark~5.22]{TY}.
Martin~II and Sazdanovi\'c~\cite[pp.~1, 19]{MS} refer to invariance of
ordinary magnitude homology under twists. The result of Roff cited there
concerns magnitude, and the computations in \cite[Figure~8]{MS} concern
Eulerian magnitude homology.

For gluing along an edge $K$, the excision and Mayer--Vietoris theorems
of \cite{HW,TY} require that on one side every vertex connected to $K$
have a unique nearest vertex in $K$ (its \emph{projection}).
In a general Whitney twist along an edge, however,
both $G$ and $H$ may contain vertices equidistant from $0$ and $1$ alongside
vertices closer to one endpoint than the other. Figure~\ref{fig:diamonds}
shows an example from Tajima's thesis \cite[Example~5.3.7]{T}: the vertices
$x$ and $y$ are equidistant from $0$ and $1$, while the two degree-$2$
vertices $u$ and $v$ lie at distance $2$ in $X$ and at distance $3$ in $Y$.
Fixed-endpoint summands can change under the twist. For instance, keeping
the labels of $K$ fixed on the $G$ side, the edge $1v$ occurs only in $X$.
Thus $\M_1(X;1,v) \cong S^1$ whereas $\M_1(Y;1,v) = \pt$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8.6mm,y=8.6mm,line width=.65pt,
    dot/.style={circle,fill=black,inner sep=1.55pt},
    shared/.style={circle,draw=black,fill=white,inner sep=2.05pt}]
  \foreach \offset/\edgeend/\tip/\graphname/\yside/\vpos in
      {0/1/2.9/X/left/right, 6.5/0/-0.5/Y/right/left}{
    \begin{scope}[shift={(\offset,0)}]
      \coordinate (a0) at (0,0);
      \coordinate (a1) at (2.4,0);
      \coordinate (xpt) at (1.2,1.05);
      \coordinate (ypt) at (1.2,-1.05);
      \coordinate (upt) at (2.9,1.28);
      \coordinate (vpt) at (\tip,-1.28);
      \draw[inkblue] (a0)--(xpt)--(a1) (xpt)--(upt)--(a1);
      \draw[ochre] (a0)--(ypt)--(a1) (ypt)--(vpt)--(a\edgeend);
      \draw[line width=1.25pt] (a0)--(a1);
      \node[shared,label=left:{$0$}] at (a0) {};
      \node[shared,label=right:{$1$}] at (a1) {};
      \node[dot,label=left:{$x$}] at (xpt) {};
      \node[dot,label=\yside:{$y$}] at (ypt) {};
      \node[dot,label=right:{$u$}] at (upt) {};
      \node[dot,label=\vpos:{$v$}] at (vpt) {};
      \node at (1.2,-1.88) {$\graphname$};
    \end{scope}
  }
\end{tikzpicture}
\caption{A Whitney twist along an edge $K=01$, after
\cite[Example~5.3.7]{T} (with the names of $X$ and $Y$ interchanged). The
upper graph $G$ stays fixed and the lower graph $H$ is turned over. Neither
side projects to $K$, and the distance between $u$ and $v$ changes from $2$
in $X$ to $3$ in $Y$.}\label{fig:diamonds}
\end{figure}

Our main result settles the edge case affirmatively at the level of pointed
homotopy types.

\begin{theorem}\label{thm:main}
Let $X$ and $Y$ be finite simple graphs differing by a Whitney twist along an
edge. Then for every integer $\ell \geq 0$ there is a pointed homotopy
equivalence
\[
  \M_\ell(X) \simeq \M_\ell(Y).
\]
Consequently, for every $k, \ell \geq 0$ and every abelian group $A$,
\[
  \MH_{k,\ell}(X;A) \cong \MH_{k,\ell}(Y;A).
\]
\end{theorem}

In contrast, we show that this invariance does not extend to general sycamore
twists, giving a negative answer to the general question of Tajima and
Yoshinaga~\cite[Remark~5.22]{TY}.

\begin{theorem}\label{thm:counterexample}
There exist $12$-vertex finite simple graphs $Z_{01}$ and $Z_{02}$ differing
by a sycamore twist along a triangle (hence satisfying
$\Mag(Z_{01})=\Mag(Z_{02})$) such that
\[
  \MH_{3,5}(Z_{01};\Z) \cong \Z^{14}
  \qquad\text{and}\qquad
  \MH_{3,5}(Z_{02};\Z) \cong \Z^{12}.
\]
In particular, $\M_5(Z_{01}) \not\simeq \M_5(Z_{02})$.
\end{theorem}

\subsection*{Overview of the proof and organization of the paper}
A simplex of $\M_\ell(Z)$ is given by a tuple $z=[z_0,\ldots,z_k]$ of vertices
of total length $\ell$. Calling vertices outside the common edge $K$
\emph{exterior vertices}, we record the alternating sequence of visits that
$z$ makes to $G\setminus K$ and $H\setminus K$ as a word $\Slist$ in $\{G,H\}$.
In Section~\ref{sec:tuples} we recall the simplicial model of $\M_\ell(Z)$ and
show that length-preserving face deletions cannot erase a visit, yielding a
pointed wedge decomposition $\M_\ell(Z) \cong \bigvee_{\Slist} \M_\ell(Z;\Slist)$.
Since words of length at most $1$ involve only one side, we fix an alternating
word $\Slist = S_1\cdots S_m$ with $m \geq 2$.

To compare $\M_\ell(X;\Slist)$ and $\M_\ell(Y;\Slist)$, we decouple the
$m-1$ transitions so that the edge gluing can be reversed one crossing at a
time. In Section~\ref{sec:cuts} we assign an independent copy $P_j$ of $S_j$
to each visit and glue consecutive copies along $K$ using an arbitrary list
$\glue = (\alpha_1,\ldots,\alpha_{m-1})$ of permutations of $\{0,1\}$. By tagging every entry with the index of its copy, and allowing vertices of
$K$ between visits to be placed on either side of the cut, we obtain a finite
CW filtration $\D_s^{\glue}$ by length and its exact-length quotient
$\T_\ell^{\glue} = \D_\ell^{\glue}/\D_{\ell-1}^{\glue}$. At the two extremes
corresponding to $X$ and $Y$, forgetting the tags yields a pointed homotopy
equivalence $\T_\ell^{\glue_Z} \xrightarrow{\,\simeq\,} \M_\ell(Z;\Slist)$
(Proposition~\ref{prop:erase}).

We then isolate a single cut and split each tagged tuple into a left part $p$
and a right part $q$ (Section~\ref{sec:join}). The simplex on $p\cut q$ is the
simplicial join of the simplices on $p$ and $q$; because the total barycentric
weight on the left side vanishes or equals $1$ precisely when one side
disappears and collapses to the basepoint, it provides a natural reduced
suspension coordinate. Measuring the length needed for $p$ (or $q$) to reach
each endpoint $i \in \{0,1\}$ defines pointed subcomplexes $A_i(n)$ and
$B_i(n)$, and Proposition~\ref{prop:join} identifies $\D_s^{\glue}$ compatibly
for all $s \leq N$ with the union of smash products
\[
  \D_s^{\glue} \;\cong\;
  \bigcup_{\substack{0 \leq n \leq s\\ i \in \{0,1\}}}
  \bigl(\Sigma A_i(n)\bigr) \sm B_{\alpha(i)}(s-n).
\]

Section~\ref{sec:switch} contains the topological core of the proof. Each
$A_i(n)$ is pointed contractible (by appending endpoint $i$), and because $0$
and $1$ are adjacent, the unions $U_n = A_0(n)\cup A_1(n)$ and intersections
$I_n = A_0(n)\cap A_1(n)$ interleave as
$U_{n-1} \subseteq I_n \subseteq A_i(n) \subseteq U_n$. Exchanging two
contractible subcomplexes along a common subcomplex $C$ reflects the
suspension coordinate of their union $\Sigma C$. Since each piece
$\Sigma A_i(n)$ already carries the suspension coordinate from the join, this
reflection can be rotated into the original suspension coordinate inside
$S^1 \sm S^1 \cong S^2$. Inducting along the interleaving produces a
\emph{single} pointed self-map $F\colon \Sigma U_N \to \Sigma U_N$ that swaps
$\Sigma A_0(n)$ and $\Sigma A_1(n)$ and acts on $\Sigma I_n$ as the $n$-fold
suspension reflection $r^n$ (Lemma~\ref{lem:switch}).

In Section~\ref{sec:finish}, applying $F \sm \id$ to the join decomposition
yields compatible homotopy equivalences at lengths $\ell$ and $\ell-1$, hence
on the quotient $\T_\ell^{\glue}$ (Proposition~\ref{prop:flip}); flipping the
cuts one by one proves Theorem~\ref{thm:main}. Finally,
Section~\ref{sec:triangle} explains why this mechanism breaks down for three
gluing vertices and proves Theorem~\ref{thm:counterexample}.

\section{Magnitude homotopy types and visit decompositions}\label{sec:tuples}

Throughout the paper, a \emph{graph} means a finite, simple, undirected graph
(possibly disconnected). We equip the vertex set $V(Z)$ of a graph $Z$ with
its shortest-path metric $d_Z$, taking $d_Z(u,v) = \infty$ if $u$ and $v$ lie
in distinct connected components.

\subsection{The pointed space at a fixed length}
For an integer $k \geq 0$ and a $(k+1)$-tuple $z = [z_0,\ldots,z_k]$ of
vertices in a graph $Z$, the \emph{length} of $z$ is
\[
  L(z) = \sum_{a=1}^k d_Z(z_{a-1}, z_a),
\]
with the convention that a $1$-tuple $[z_0]$ has length $0$. By the triangle
inequality, deleting an entry $z_a$ produces a $k$-tuple $d_a z$ with
$L(d_a z) \leq L(z)$, while duplicating an entry $z_a$ produces a
$(k+2)$-tuple $s_a z$ with $L(s_a z) = L(z)$. Notice that the simplicial
dimension $k$ and the length $L(z)$ are independent parameters: for instance,
in Figure~\ref{fig:diamonds}, the tuples $[x,y]$ and $[x,0,y]$ both have
length $2$, but represent a $1$-simplex and a $2$-simplex, respectively.

We use standard conventions for pointed simplicial sets and their geometric
realizations (see \cite[Chapter~I]{GJ} or \cite{Mi}). Every simplicial set we
consider has only finitely many nondegenerate simplices, so its geometric
realization is a finite pointed CW complex with one open $k$-cell for each
nondegenerate nonbasepoint $k$-simplex, and any pointed simplicial subset
realizes to a subcomplex. We write points of the realization as
$[z; t_0,\ldots,t_k]$, where $z$ is a $k$-simplex and
$(t_0,\ldots,t_k) \in \Delta^k = \{(t_0,\ldots,t_k) \in \R_{\geq 0}^{k+1} \mid
\sum_{a=0}^k t_a = 1\}$ are its barycentric coordinates; all basepoint
simplices collapse to the basepoint $\pt$.

Fix an integer $\ell \geq 0$. The tuples of vertices of $Z$ of length at most
$\ell$ form a simplicial set under deletion and repetition. Adding a disjoint
basepoint and collapsing the simplicial subset of tuples of length strictly
less than $\ell$ produces a pointed simplicial set whose geometric realization
is denoted $\M_\ell(Z)$ and called the \emph{pointed magnitude homotopy type}
of $Z$ at length $\ell$ \cite[Definition~40]{HW}. Equivalently, the
nonbasepoint $k$-simplices of $\M_\ell(Z)$ are the $(k+1)$-tuples of length
exactly $\ell$, and a face $d_a z$ is sent to the basepoint whenever
$L(d_a z) < \ell$. Since every nondegenerate nonbasepoint tuple has strictly
positive steps summing to $\ell$, its dimension is at most $\ell$, so
$\M_\ell(Z)$ is a finite pointed CW complex.

In $\M_\ell(Z)$ (and in the similar tuple-based simplicial sets introduced
later, where faces delete entries and degeneracies repeat entries), every
nonbasepoint point has a unique normal form $[z; t_0,\ldots,t_k]$ with
strictly positive weights $t_a > 0$ and distinct consecutive entries. It is
obtained by dropping zero-weight entries and summing the weights across each
run of equal consecutive entries.

The reduced cellular chain complex $\MC_{*,\ell}(Z)$ of $\M_\ell(Z)$ is the
free abelian group generated in degree $k$ by the $(k+1)$-tuples
$z = [z_0,\ldots,z_k]$ of length $\ell$ with distinct consecutive entries,
equipped with the differential
\begin{equation}\label{eq:boundary}
  \partial z =
  \sum_{\substack{0 < a < k\\ L(d_a z) = \ell}} (-1)^a d_a z.
\end{equation}
Indeed, deleting either end $z_0$ or $z_k$ of a nondegenerate tuple with
$k \geq 1$ strictly shortens the tuple, and if an internal deletion $d_a z$
creates equal adjacent entries $z_{a-1} = z_{a+1}$ then it removes a positive
round trip $d_Z(z_{a-1},z_a)+d_Z(z_a,z_{a+1}) > 0$ and therefore also lowers
the length. This chain complex is precisely the magnitude chain complex of
Hepworth and Willerton \cite[Lemma~42]{HW}, so for every abelian group $A$,
\[
  \widetilde{H}_k(\M_\ell(Z); A) \cong \MH_{k,\ell}(Z; A).
\]

\begin{remark}\label{rem:models}
Associating to each entry $z_a$ of a nondegenerate tuple $z = [z_0,\ldots,z_k]$
of length $\ell$ the cumulative distance $t_a = L([z_0,\ldots,z_a])$ yields a
strictly increasing sequence $0 = t_0 < t_1 < \cdots < t_k = \ell$ satisfying
$t_a - t_{a-1} = d_Z(z_{a-1},z_a)$. Conversely, whenever $0 = t_0 < \cdots <
t_k = \ell$ satisfies $t_a - t_{a-1} \geq d_Z(z_{a-1},z_a)$ and
$L(z) = \ell$, equality must hold in every step. This identifies the
nondegenerate simplices and face maps of $\M_\ell(Z)$ with those of the
causal order complex model of Tajima and Yoshinaga
\cite[Definition~4.4, Remark~4.5, and Theorem~4.7]{TY}.

For $\ell>0$, write $\M_\ell(Z;a,b)$ for the wedge summand of tuples
from $a$ to $b$. It is a point if $d_Z(a,b)>\ell$. If $d_Z(a,b)\leq\ell$,
Tajima and Yoshinaga \cite[Proposition~4.17 and Theorem~4.21]{TY} identify
its homotopy type with the quotient of the doubly suspended
Asao--Izumihara pair \cite{AI}. Here suspension is taken on pairs, with the conventions
of \cite[formulas (16)--(18)]{TY} distinguishing the complex consisting
only of the empty simplex from the void complex. For instance, if $a$ and
$b$ are adjacent and $\ell=1$, the resulting pair is $(\I,\{0,1\})$ and
its quotient is $S^1$. We keep both endpoints and work directly with
the simplicial model $\M_\ell(Z)$.
\end{remark}

\subsection{Reduction to connected graphs and a shortest-path lemma}
Let $X$ and $Y$ be graphs differing by a Whitney twist along an edge $K$, as
in the introduction. Since the distance between vertices in distinct connected
components is $\infty$, every finite-length tuple lies inside a single
connected component, so $\M_\ell(Z)$ decomposes as the pointed wedge sum of
$\M_\ell(C)$ over the connected components $C$ of $Z$. Any connected component
of $G$ or $H$ not containing $K$ gives identical wedge summands in $\M_\ell(X)$
and $\M_\ell(Y)$. We may therefore assume without loss of generality that $G$
and $H$ are connected.

When $\ell = 0$, the only nondegenerate tuples of length $0$ are $1$-tuples
$[v]$ for $v \in V(Z)$, so $\M_0(Z)$ is the discrete space $V(Z)_+$ with a
disjoint basepoint. Since $|V(X)| = |V(Y)|$, we have $\M_0(X) \cong \M_0(Y)$.
From now on we fix an integer $\ell \geq 1$.

In Section~\ref{sec:cuts} we will glue not just two graphs, but an arbitrary
finite collection of graphs along a single common edge $K$. Call a vertex
outside $K$ an \emph{exterior vertex}. The following elementary observation
governs shortest paths in any such gluing.

\begin{lemma}\label{lem:short}
Let a finite collection of graphs be glued along a single common edge $K$,
with no other identifications. A path between two vertices belonging to the
same graph in the collection cannot be a shortest path if it visits an
exterior vertex of another graph. In particular, every graph in the
collection, and more generally the union of any nonempty subcollection, is
isometrically embedded.
\end{lemma}

\begin{proof}
Let $U$ be the union of a nonempty subcollection of the glued graphs. Any path
with endpoints in $U$ that visits an exterior vertex outside $U$ must leave
$U$ through some vertex of $K$ and later return to $U$ through some vertex of
$K$. The resulting subpath between those two vertices of $K$ has length at
least $2$, whereas the same two vertices are joined inside $K$ by a path of
length $0$ or $1$. Replacing the subpath strictly shortens the path.
\end{proof}

\subsection{Recording successive visits}
Let $Z$ be either $X$ or $Y$. Given a finite-length tuple $z$ of vertices of
$Z$, erase all entries lying in $K$, replace each remaining entry by the
letter $G$ or $H$ indicating which graph it belongs to, and collapse each
maximal run of identical letters to a single letter. We call the resulting
alternating word $\Slist$ in $\{G,H\}$ the \emph{word} of $z$. For example, if
$x, x' \in G \setminus K$ and $y \in H \setminus K$, then
\[
  [0,x,1,x',0,y,1,x] \;\longmapsto\; GGHG \;\longmapsto\; GHG.
\]
Each letter of $\Slist$ records a distinct \emph{visit} to the exterior of $G$
or $H$; in the example above, the two visits to $G$ correspond to the first
and third positions of $GHG$.

\begin{lemma}\label{lem:word}
For $Z \in \{X,Y\}$, the word of a tuple is preserved by entry repetitions and
by all length-preserving deletions. Consequently, there is a pointed
homeomorphism
\[
  \M_\ell(Z) \;\cong\; \bigvee_{\Slist} \M_\ell(Z;\Slist),
\]
where $\M_\ell(Z;\Slist)$ is the subcomplex spanned by the tuples of length
$\ell$ and word $\Slist$ together with the basepoint.
\end{lemma}

\begin{proof}
Repeating an entry clearly leaves the word unchanged. Now suppose a deletion
$d_a z$ preserves length. Deleting $z_a$ can alter the word only if $z_a$ is
the unique exterior vertex of its visit; suppose for contradiction that this
is the case, say $z_a \in G \setminus K$ (the case $H \setminus K$ is
identical).

If $a = 0$, then $L(d_0 z) = L(z)$ forces $d_Z(z_0, z_1) = 0$, so
$z_1 = z_0 \in G \setminus K$, contradicting that $z_0$ is the sole exterior
entry of its visit; the case $a = k$ is symmetric. If $0 < a < k$, then
neither $z_{a-1}$ nor $z_{a+1}$ can lie in $G \setminus K$ (otherwise it would
belong to the same visit as $z_a$), so both $z_{a-1}$ and $z_{a+1}$ lie in
$H$ (possibly in $K$). Since $L(d_a z) = L(z)$, we have
$d_Z(z_{a-1}, z_{a+1}) = d_Z(z_{a-1}, z_a) + d_Z(z_a, z_{a+1})$, so
concatenating shortest paths from $z_{a-1}$ to $z_a$ and from $z_a$ to
$z_{a+1}$ produces a shortest path in $Z$ between two vertices of $H$ passing
through an exterior vertex $z_a \in G \setminus K$, contradicting
Lemma~\ref{lem:short}.

Thus the nonbasepoint simplices of $\M_\ell(Z)$ partition into pointed
simplicial subsets indexed by the word $\Slist$, giving the claimed wedge
decomposition. (Only finitely many words occur, since any nondegenerate tuple
of length $\ell$ has at most $\ell+1$ entries.)
\end{proof}

For the empty word $\Slist = \varnothing$, the summand $\M_\ell(Z;\varnothing)$
uses only vertices of $K$; for the one-letter words $G$ and $H$, the summands
$\M_\ell(Z;G)$ and $\M_\ell(Z;H)$ use only vertices of $G$ or of $H$,
respectively, with distances determined inside that single subgraph by
Lemma~\ref{lem:short}. Using the local vertex labels of $G$ and $H$, these
three summands are canonically pointed homeomorphic for $X$ and $Y$.

To prove Theorem~\ref{thm:main}, it therefore suffices to fix an alternating
word
\[
  \Slist = S_1 S_2 \cdots S_m \qquad (m \geq 2),
\]
where each $S_j \in \{G,H\}$ and $S_j \neq S_{j+1}$, and to show that
$\M_\ell(X;\Slist) \simeq \M_\ell(Y;\Slist)$.

\section{Tagged cuts and independent edge identifications}\label{sec:cuts}

\subsection{Why we separate visits and keep all cuts}
When a tuple crosses back and forth between $G$ and $H$ repeatedly (for
example, along the word $GHG$), reversing the gluing of $K$ simultaneously at
every crossing is hard to control directly. Instead, we assign to each letter
$S_j$ of $\Slist$ its own independent copy $P_j$ of that graph and allow the
edge identification $\alpha_j$ between consecutive copies $P_j$ and $P_{j+1}$
to be chosen independently for each $j = 1,\ldots,m-1$. This decouples the
transitions and lets us pass from $X$ to $Y$ by flipping one gluing
identification at a time.

At the same time, vertices of the common edge $K$ appearing between two
consecutive exterior visits can naturally be assigned to either side of the
transition. For instance, in the word $GH$ with matching labels, the tuple
$[x,0,y]$ admits the two cuts
\[
  [x,0] \cut [y] \qquad\text{and}\qquad [x] \cut [0,y].
\]
Both appear as faces of the $3$-simplex $[x,0] \cut [0,y]$, where the two
occurrences of $0$ carry different visit tags and are separated by a step of
length $0$. Allowing all such tagged cuts keeps the left and right portions
of a tuple independent, which will enable the join decomposition of
Section~\ref{sec:join}.

\subsection{Copies with independent identifications}
For each $j \in \{1,\ldots,m\}$, let $P_j$ be a copy of $S_j$, and denote the
endpoints of its chosen edge by $0_j$ and $1_j$. Fix a sequence
\[
  \glue = (\alpha_1, \ldots, \alpha_{m-1})
\]
of permutations of $\{0,1\}$. We form a graph $P^{\glue}$ from the disjoint
union $\bigsqcup_{j=1}^m P_j$ by identifying the vertex $i_j \in P_j$ with
$\alpha_j(i)_{j+1} \in P_{j+1}$ for each $j = 1,\ldots,m-1$ and $i \in \{0,1\}$,
keeping a single copy of the common edge $K$. Because the copies are
glued sequentially along a line, each endpoint of $P_1$ determines a unique
endpoint in every other copy $P_j$, so $P^{\glue}$ is a gluing of the $m$
graphs $P_1,\ldots,P_m$ along a single common edge $K$ with disjoint sets of
exterior vertices.

A \emph{tagged tuple} is a finite sequence of elements of the disjoint union
$\bigsqcup_{j=1}^m V(P_j)$ whose copy indices (called \emph{tags}) are
nondecreasing. Thus, even on the common edge $K$, an entry remembers which
copy $P_j$ it comes from. Grouping consecutive entries of the same tag $j$
into a (possibly empty) subtuple $p_j$ of vertices in $P_j$, we write a tagged
tuple as
\[
  p_1 \cut p_2 \cut \cdots \cut p_m.
\]
The \emph{length} $L(p_1\cut\cdots\cut p_m)$ of a tagged tuple is defined by
mapping every entry into $V(P^{\glue})$ via the natural quotient map
$\bigsqcup_{j=1}^m V(P_j) \to V(P^{\glue})$ and taking the length of the
resulting tuple in $P^{\glue}$. We call a tagged tuple \emph{admissible} if
every block $p_j$ ($1 \leq j \leq m$) contains at least one exterior vertex of
$P_j$.

Deleting an entry of a tagged tuple leaves the tags of all remaining entries
unchanged, and repeating an entry duplicates both the vertex and its tag.
Neither operation can increase length (by the triangle inequality in
$P^{\glue}$) or create an exterior vertex in a block that lacked one.

\begin{definition}\label{def:D}
For any integer $s \geq 0$, let $\D_s^{\glue}$ be the geometric realization of
the pointed simplicial set whose nonbasepoint simplices are the admissible
tagged tuples of length at most $s$, with all nonadmissible tuples collapsed
to the basepoint. Set $\D_{-1}^{\glue} = \pt$, and for $\ell \geq 0$ define
the quotient space
\begin{equation}\label{eq:layer}
  \T_\ell^{\glue} = \D_\ell^{\glue} / \D_{\ell-1}^{\glue}.
\end{equation}
\end{definition}

Let us verify that $\D_s^{\glue}$ is a finite CW complex. In a nondegenerate
tagged tuple, consecutive entries must differ in $\bigsqcup_{j=1}^m V(P_j)$.
Consequently, a step of length $0$ can occur only between two copies of the
same vertex of $K$ with strictly increasing tags, so there are at most $m-1$
steps of length $0$. Since there are at most $s$ steps of positive length,
every nondegenerate simplex of $\D_s^{\glue}$ has dimension at most $s+m-1$.
As $\bigsqcup_{j=1}^m V(P_j)$ is finite, $\D_s^{\glue}$ is a finite pointed
CW complex and $\D_{s-1}^{\glue}$ is a subcomplex. Passing to the quotient
$\T_\ell^{\glue}$ simply collapses all simplices of length strictly less than
$\ell$, so the nonbasepoint simplices of $\T_\ell^{\glue}$ are the admissible
tagged tuples of length exactly $\ell$.

\subsection{Forgetting the tags at fixed length}
Let $\sigma = (0\;1)$ denote the nontrivial permutation of $\{0,1\}$, and set
\[
  \glue_X = (\id, \ldots, \id), \qquad \glue_Y = (\sigma, \ldots, \sigma).
\]
For $Z \in \{X,Y\}$, there is a canonical graph homomorphism
$\pi_Z \colon P^{\glue_Z} \to Z$ sending each copy $P_j$ identically onto
$S_j \subset Z$ in local vertex labels. Indeed, since $\Slist$ alternates
between $G$ and $H$, every consecutive pair $(P_j, P_{j+1})$ consists of one
copy of $G$ and one copy of $H$; for $Z = X$ the gluing matches equal labels,
and for $Z = Y$ it matches opposite labels in either direction because
$\sigma^{-1} = \sigma$. Applying $\pi_Z$ entrywise forgets the tags of a
tagged tuple.

\begin{remark}
Intermediate lists $\glue$ (such as $(\sigma,\id)$ for the word $GHG$) also
define valid graphs $P^{\glue}$ and spaces $\T_\ell^{\glue}$, even though
there is no graph map $P^{\glue} \to X$ or $P^{\glue} \to Y$ identifying the
two copies of $G$. We only forget tags at the two endpoints $\glue_X$ and
$\glue_Y$ of our comparison.
\end{remark}

\begin{proposition}\label{prop:erase}
For $Z \in \{X,Y\}$ and $\ell \geq 1$, forgetting the tags induces a pointed
homotopy equivalence
\[
  e \colon \T_\ell^{\glue_Z} \longrightarrow \M_\ell(Z;\Slist).
\]
\end{proposition}

\begin{proof}
We work on the underlying pointed simplicial sets (whose nonbasepoint
simplices are the admissible tagged tuples of length $\ell$ and the untagged
tuples of length $\ell$ and word $\Slist$, respectively) and pass to geometric
realization at the end. We check that forgetting tags defines a simplicial map
$e$, construct a simplicial section $c$ with $ec = \id$, and build a
simplicial homotopy between $ce$ and $\id$.

\smallskip\noindent
\emph{Step 1. Well-definedness of $e$.}
In any admissible tagged tuple $z = p_1\cut\cdots\cut p_m$, two consecutive
entries lie either in the same copy $P_j$ or in consecutive copies
$P_j, P_{j+1}$ (skipping a copy $P_r$ would force $p_r$ to be empty,
contradicting admissibility). By Lemma~\ref{lem:short}, a single copy $P_j$
embeds isometrically in both $P^{\glue_Z}$ and $Z$, and the union of two
consecutive copies $P_j \cup P_{j+1}$ is isomorphic to $Z$ via $\pi_Z$ and
embeds isometrically in $P^{\glue_Z}$. Hence $\pi_Z$ preserves the distance
between every consecutive pair of entries of $z$ (including zero steps across
a cut), and therefore $L(\pi_Z(z)) = L(z)$. Notice that this step-by-step
argument is essential when a graph appears more than once in $\Slist$: in
$GHG$, two copies of the same exterior vertex of $G$ collide under $\pi_Z$,
but admissibility prevents them from ever being consecutive.

Since each $p_j$ contains an exterior vertex of $P_j$, the untagged tuple
$\pi_Z(z)$ has word $\Slist$. If a face $d_a z$ remains admissible, the same
length preservation applies to it; if $d_a z$ becomes nonadmissible, then it
erases an entire visit, so $d_a(\pi_Z(z))$ changes the word and therefore has
strictly smaller length by Lemma~\ref{lem:word}. In both cases, passing to the
exact-length quotients makes $e$ commute with all face maps. Degeneracies
clearly commute with forgetting tags. Thus $e$ is a well-defined map of
pointed simplicial sets.

\smallskip\noindent
\emph{Step 2. The section $c$ via latest cuts.}
Given a tuple $z = [z_0,\ldots,z_k]$ in $\M_\ell(Z;\Slist)$, assign tags to
its entries by the following rule: each exterior entry receives the index
$j \in \{1,\ldots,m\}$ of its visit; each entry in $K$ appearing before the
first exterior entry receives tag $1$; and every other entry in $K$ receives
the tag of the most recent exterior entry to its left. Equivalently, cut $j$
is placed immediately before the first exterior entry of visit $j+1$, which is
the latest possible position for each cut. On vertices of $K$, the assigned tag
$j$ specifies which local label in $P_j$ to use via $\pi_Z|_{P_j}$. Clearly
the resulting tagged tuple $c(z)$ is admissible, satisfies $\pi_Z(c(z)) = z$,
and hence has length $\ell$ by Step~1.

To verify that $c$ commutes with face maps, let $d_a z$ be a length-preserving
deletion. (Any length-decreasing face maps to the basepoint on both sides.)
Deleting an entry in $K$ does not change which exterior entry precedes any
other entry, so it commutes with the tagging rule. Suppose now that $z_a$ is
an exterior entry, belonging to visit $r$. By Lemma~\ref{lem:word}, $z_a$ is
not the unique exterior entry of visit $r$. Deleting $z_a$ can alter the
assigned tag of some later entry only if $r \geq 2$, $z_a$ is the \emph{first}
exterior entry of visit $r$, and the immediately following entry $z_{a+1}$
lies in $K$ (if $z_a$ is preceded by an exterior entry of visit $r$, or if
$r = 1$, or if $z_{a+1}$ is also an exterior entry of visit $r$, then no entry
of $K$ changes its tag). In that remaining case, however, $z_{a-1}$ belongs
either to visit $r-1$ or to $K$, while $z_{a+1} \in K$; hence $z_{a-1}$ and
$z_{a+1}$ both lie in the graph opposite to $S_r$, whereas $z_a$ is an
exterior vertex of $S_r$. By Lemma~\ref{lem:short}, no shortest path between
$z_{a-1}$ and $z_{a+1}$ can pass through $z_a$, contradicting
$L(d_a z) = L(z)$. Thus $c$ commutes with all face maps. Since repeating an
entry repeats its assigned tag, $c$ is a pointed simplicial map with
$ec = \id$.

\smallskip\noindent
\emph{Step 3. A simplicial homotopy from $ce$ to $\id$.}
For a nonbasepoint $k$-simplex $z$ of $\T_\ell^{\glue_Z}$, let
$(a_0,\ldots,a_k)$ be its given sequence of tags and let $(b_0,\ldots,b_k)$ be
the sequence of tags of $ce(z)$. Both sequences are nondecreasing and agree at
every exterior entry. Because the latest cuts assign the smallest admissible
tag to every entry in $K$, we have $b_h \leq a_h$ for all $0 \leq h \leq k$.

Recall that a $k$-simplex of the simplicial interval $\Delta[1]$ is a
nondecreasing sequence $\epsilon = (\epsilon_0,\ldots,\epsilon_k)$ of zeros
and ones. Given a nonbasepoint $k$-simplex $z$ of $\T_\ell^{\glue_Z}$ and such
a sequence $\epsilon$, define $H_k(z,\epsilon)$ to be the tagged tuple with
the same underlying vertices in $Z$ as $e(z)$ and with tags
\begin{equation}\label{eq:prism}
  h \longmapsto
  \begin{cases}
    b_h & \text{if } \epsilon_h = 0,\\
    a_h & \text{if } \epsilon_h = 1,
  \end{cases}
\end{equation}
sending the basepoint to itself. At the transition from $0$ to $1$ we have
$b_h \leq a_h \leq a_{h+1}$, so the new tags remain nondecreasing; they agree
with $a_h$ on all exterior entries, so $H_k(z,\epsilon)$ is admissible and has
length $\ell$ by Step~1. Deleting index $r$ simultaneously from $z$ and
$\epsilon$ matches \eqref{eq:prism} on $d_r z$ by Steps~1 and~2 (and collapses
to the basepoint whenever $d_r z$ does, since $e(d_r z)$ then shortens), and
repetitions similarly commute with \eqref{eq:prism}. Thus \eqref{eq:prism}
defines a pointed simplicial homotopy (a map from the smash product of the
underlying pointed simplicial set with $\Delta[1]_+$) from $ce$ to $\id$.
Because the simplicial set has finitely many nondegenerate simplices,
geometric realization commutes with taking the product with $\Delta[1]$
\cite{Mi}, yielding a pointed homotopy
$H \colon \T_\ell^{\glue_Z} \times \I \to \T_\ell^{\glue_Z}$ from $ce$ to
$\id$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.86cm,y=.71cm,font=\small]
\foreach \y/\x/\title in {2.5/2/{original cut},1.25/3.6/{moving cut},0/5/{latest cut}}{
  \node[anchor=east] at (-.27,\y) {\title};
  \fill[inkblue!13] (0,\y-.38) rectangle (\x,\y+.38);
  \fill[ochre!13] (\x,\y-.38) rectangle (7,\y+.38);
  \draw (0,\y-.38) rectangle (7,\y+.38);
  \draw (2,\y-.38)--(2,\y+.38) (5,\y-.38)--(5,\y+.38);
  \draw[line width=1.35pt] (\x,\y-.47)--(\x,\y+.47);
  \node at (1,\y) {$x_G$};
  \node at (6,\y) {$y_H$};
}
\node at (3.5,2.5) {$0_H$};
\node at (2.8,1.25) {$0_G$};
\node at (4.3,1.25) {$0_H$};
\node at (3.5,0) {$0_G$};
\end{tikzpicture}
\caption{The reversed homotopy $\bar H(z,u)=H(z,1-u)$ from $\id$ to $ce$ in
Proposition~\ref{prop:erase}. The subintervals represent the barycentric
weights of $[x_G, 0_H, y_H]$. As the parameter $u \in \I$ sweeps across the
interval, the cut slides across the weight of $0$, splitting it temporarily
into $0_G$ and $0_H$ separated by a step of length $0$.}\label{fig:cut}
\end{figure}

Geometrically, the reversed homotopy $\bar H$ has a direct description
(Figure~\ref{fig:cut}). Partition $\I$ into consecutive
subintervals whose lengths are the barycentric weights of a point
$[z; t_0,\ldots,t_k]$. At time $u \in \I$, assign the new tags $b_h$ to the
portion of the partition lying in $[0,u]$ and the old tags $a_h$ to the
portion in $[u,1]$. When $u$ falls in the interior of a subinterval with
$b_h<a_h$, the corresponding vertex of $K$ splits into two consecutive
copies carrying tags $b_h$ and $a_h$ with weights summing to $t_h$. This illustrates
precisely why allowing zero steps across cuts is so convenient.

\begin{example}\label{ex:shorter}
Passing to the exact-length quotient $\T_\ell^{\glue_Z}$ before defining the
section $c$ is essential. Glue two triangles along $K = 01$ with exterior
vertices $x \in G$ and $y \in H$, using matching labels, and consider the
length-$4$ tuple $[x,y,0,y]$ of word $GH$. Its latest cut is
$[x] \cut [y,0,y]$, whose face obtained by deleting the first $y$ is
$[x] \cut [0,y]$. On the other hand, deleting the first $y$ first gives
$[x,0,y]$, whose latest cut is $[x,0] \cut [y]$. The two cuts disagree, but
the deletion lowers the length from $4$ to $2$, so both faces collapse to the
basepoint in $\T_4^{\glue_X}$.
\end{example}

\section{Splitting at a single cut}\label{sec:join}

We now return to an arbitrary list $\glue = (\alpha_1,\ldots,\alpha_{m-1})$
of edge identifications for our fixed word $\Slist = S_1\cdots S_m$
($m \geq 2$). Fix a cut index $j \in \{1,\ldots,m-1\}$ and set
$\alpha = \alpha_j$. Our goal in the next three sections is to show that
replacing $\alpha$ by $\alpha\circ\sigma$ preserves the pointed homotopy type
of $\T_\ell^{\glue}$.

Let $P_{\leq j}$ be the graph obtained by gluing $P_1,\ldots,P_j$ along $K$
via $(\alpha_1,\ldots,\alpha_{j-1})$, and let $P_{>j}$ be the graph obtained
by gluing $P_{j+1},\ldots,P_m$ along $K$ via $(\alpha_{j+1},\ldots,\alpha_{m-1})$.
Then $P^{\glue}$ is simply the gluing of $P_{\leq j}$ and $P_{>j}$ along their
common edge via $\alpha$, identifying $i_j \in P_{\leq j}$ with
$\alpha(i)_{j+1} \in P_{>j}$. By Lemma~\ref{lem:short}, both $P_{\leq j}$ and
$P_{>j}$ embed isometrically in $P^{\glue}$, and their internal metrics are
independent of $\alpha$.

We split each tagged tuple $p_1\cut\cdots\cut p_m$ at cut $j$ into a
\emph{left tuple} $p$ (with tags in $\{1,\ldots,j\}$) and a \emph{right tuple}
$q$ (with tags in $\{j+1,\ldots,m\}$):
\[
  \underbrace{p_1 \cut \cdots \cut p_j}_{p}
  \;\Big\vert\;
  \underbrace{p_{j+1} \cut \cdots \cut p_m}_{q}.
\]
We keep all internal tags inside $p$ and $q$. Call a left tuple $p$
\emph{admissible} if each block $p_1,\ldots,p_j$ contains an exterior vertex
of its copy, and similarly call $q$ \emph{admissible} if each block
$p_{j+1},\ldots,p_m$ contains an exterior vertex. Clearly $p\cut q$ is
admissible if and only if both $p$ and $q$ are admissible.

\subsection{Endpoint costs and contractibility}
For any nonempty left tuple $p$ with last vertex $v$, and any nonempty right
tuple $q$ with first vertex $w$, define the two \emph{endpoint costs} for
$i \in \{0,1\}$ by
\begin{equation}\label{eq:costs}
  a_i(p) = L(p) + d_{P_{\leq j}}(v, i_j), \qquad
  b_i(q) = d_{P_{>j}}(i_{j+1}, w) + L(q).
\end{equation}
Note that $a_i(p)$ depends only on $P_{\leq j}$ and $b_i(q)$ depends only on
$P_{>j}$; in particular, neither depends on $\alpha$. Since every path in
$P^{\glue}$ from $v \in P_{\leq j}$ to $w \in P_{>j}$ must pass through the
common edge $K$, and conversely shortest paths to and from either endpoint of
$K$ can be concatenated, we have
\begin{equation}\label{eq:min}
  L(p \cut q) = \min_{i \in \{0,1\}} \bigl(a_i(p) + b_{\alpha(i)}(q)\bigr).
\end{equation}
This formula remains valid if $v$ or $w$ itself lies on $K$, including when
$v$ and $w$ represent the same vertex of $P^{\glue}$ (giving a step of length
$0$).

For each integer $n \geq 0$ and each $i \in \{0,1\}$, let $A_i(n)$ be the
geometric realization of the pointed simplicial set of admissible left tuples
$p$ satisfying $a_i(p) \leq n$, with all nonadmissible left tuples collapsed
to the basepoint. Define $B_i(n)$ analogously on the right using the condition
$b_i(q) \leq n$. Let us check that these indeed form simplicial sets: deleting
the last entry $v$ of $p$ (leaving a predecessor $v'$) cannot increase $a_i$,
because the triangle inequality gives
\[
  d_{P_{\leq j}}(v', i_j) \leq d_{P_{\leq j}}(v', v) + d_{P_{\leq j}}(v, i_j);
\]
other deletions either apply the triangle inequality inside $p$ or remove the
first step. The same reasoning at the initial entry $w$ applies to $b_i(q)$,
and entry repetitions leave both costs unchanged. By the same dimension bound
as after Definition~\ref{def:D}, every $A_i(n)$ and $B_i(n)$ is a finite
pointed CW complex.

Set
\[
  I_n = A_0(n) \cap A_1(n), \qquad
  U_n = A_0(n) \cup A_1(n), \qquad
  V_n = B_0(n) \cup B_1(n),
\]
with the convention $U_{-1} = \pt$. For any fixed bound $N \geq 0$ and all
$0 \leq n \leq N$, the spaces $A_i(n)$, $I_n$, and $U_n$ are CW subcomplexes
of $U_N$, and the spaces $B_i(n)$ and $V_n$ are CW subcomplexes of $V_N$.

\begin{lemma}\label{lem:arms}
For every $n \geq 0$ and $i \in \{0,1\}$, the spaces $A_i(n)$ and $B_i(n)$
are pointed contractible. Moreover,
\begin{equation}\label{eq:interleave}
  U_{n-1} \subseteq I_n \subseteq A_i(n) \subseteq U_n.
\end{equation}
\end{lemma}

\begin{proof}
To contract $A_i(n)$, consider for any left tuple $p = [v_0,\ldots,v_k]$ the
tuple $[p, i_j]$ obtained by appending the endpoint $i_j$ (with tag $j$) at
the end. Because every entry of $p$ has tag at most $j$, the tags remain
nondecreasing. The new length is $L([p, i_j]) = L(p) + d(v_k, i_j) = a_i(p)$,
and the new last vertex is $i_j$ itself, so
$a_i([p, i_j]) = a_i(p) \leq n$. Define a homotopy
$h \colon A_i(n) \times \I \to A_i(n)$ on each simplex by
\[
  h\bigl([p; t_0,\ldots,t_k], u\bigr) =
  \bigl[[p, i_j]; (1-u)t_0, \ldots, (1-u)t_k, u\bigr]
  \qquad (u \in \I).
\]
This formula commutes with deleting zero-weight entries and with merging
adjacent identical tagged entries (if $p$ already ends with $i_j$, the last
two weights simply add). Appending $i_j \in K$ introduces no exterior vertex,
so $h$ sends the basepoint $\pt$ to $\pt$ for all $u$. Since $A_i(n)$ is a
finite CW complex, $h$ is continuous. At $u = 0$ it is the identity, and at
$u = 1$ every point maps to $[i_j]$, which is nonadmissible and therefore
equals $\pt$. Thus $A_i(n)$ is pointed contractible. Prepending $i_{j+1}$
(with tag $j+1$) to right tuples contracts $B_i(n)$ in the same way.

Finally, because $0_j$ and $1_j$ are adjacent in $P_{\leq j}$, the triangle
inequality gives $|a_0(p) - a_1(p)| \leq d(0_j, 1_j) = 1$. Hence if either
$a_0(p)$ or $a_1(p)$ is at most $n-1$, then both are at most $n$. This proves
$U_{n-1} \subseteq I_n$, and the remaining inclusions in \eqref{eq:interleave}
are immediate.
\end{proof}

\subsection{The join decomposition and the suspension coordinate}
For pointed spaces $P$ and $Q$, let
$P \sm Q = (P \times Q)/(P \times \{\pt\} \cup \{\pt\} \times Q)$ denote
their smash product, and let $\Sigma P = S^1 \sm P$ denote the reduced
suspension of $P$, where $S^1 = \I / \{0,1\}$ with basepoint $\{0,1\}$. Every
nonbasepoint point of $(\Sigma P) \sm Q$ is uniquely represented by a triple
$(t, p, q)$ with $0 < t < 1$, $p \in P \setminus \{\pt\}$, and
$q \in Q \setminus \{\pt\}$. When $P$ and $Q$ are finite pointed CW complexes
(with $0$-cell basepoints), $(\Sigma P) \sm Q$ inherits a natural finite CW
structure, and the smash product of subcomplexes is a subcomplex.

\begin{proposition}\label{prop:join}
Fix an integer $N \geq 0$. For every $0 \leq s \leq N$, there is a pointed
homeomorphism
\begin{equation}\label{eq:join}
  \D_s^{\glue} \;\cong\;
  \bigcup_{\substack{0 \leq n \leq s\\ i \in \{0,1\}}}
  \bigl(\Sigma A_i(n)\bigr) \sm B_{\alpha(i)}(s-n)
  \;\subseteq\; (\Sigma U_N) \sm V_N,
\end{equation}
and these homeomorphisms commute with the inclusions as $s$ increases.
Furthermore, each term $(\Sigma A_i(n)) \sm B_{\alpha(i)}(s-n)$ is a CW
subcomplex of $(\Sigma U_N) \sm V_N$.
\end{proposition}

\begin{proof}
Because graph distances are integers, equation~\eqref{eq:min} implies that a
pair $(p,q)$ of admissible left and right tuples satisfies
$L(p \cut q) \leq s$ if and only if there exist $i \in \{0,1\}$ and an integer
$n \in \{0,\ldots,s\}$ such that
\[
  a_i(p) \leq n \qquad\text{and}\qquad b_{\alpha(i)}(q) \leq s - n
\]
(for a minimizing $i$, simply set $n = a_i(p)$).

Now consider a point $[p\cut q; u_0,\ldots,u_a, v_0,\ldots,v_b]$ of the
simplex associated with $p\cut q$, where $u_0,\ldots,u_a$ are the barycentric
weights on $p$ and $v_0,\ldots,v_b$ are those on $q$. Let $t = \sum_{h=0}^a u_h \in \I$ be the total weight on the left side. If
$0 < t < 1$, map this point to the element
\begin{equation}\label{eq:joincoords}
  \biggl(t,\;
    \Bigl[p;\,\frac{u_0}{t},\ldots,\frac{u_a}{t}\Bigr],\;
    \Bigl[q;\,\frac{v_0}{1-t},\ldots,\frac{v_b}{1-t}\Bigr]\biggr)
\end{equation}
of $(\Sigma A_i(n)) \sm B_{\alpha(i)}(s-n) \subseteq (\Sigma U_N) \sm V_N$;
if $t = 0$ or $t = 1$ (or if either normalized side fails to be admissible),
map the point to the basepoint $\pt$.

To verify continuity on each simplex, recall that the simplex
$\Delta^{a+b+1}$ on the concatenated tuple $p\cut q$ is the simplicial join
$\Delta^a * \Delta^b$, which is the quotient of $\I \times \Delta^a \times
\Delta^b$ under the surjective map
$(t, \bar{u}, \bar{v}) \mapsto (t\bar{u}, (1-t)\bar{v})$ (compact to
Hausdorff, hence a quotient map). In the target $(\Sigma U_N) \sm V_N$, the
ends $t=0$ and $t=1$ both collapse to $\pt$, so \eqref{eq:joincoords} descends
to a continuous map on $\Delta^{a+b+1}$. Deleting zero weights and summing the
weights of consecutive equal tagged entries commute with normalization on each
side; in particular, no merging of identical entries ever occurs across the cut,
because entries on the left have tags $\leq j$ and entries on the right have
tags $> j$. Hence \eqref{eq:joincoords} defines a continuous pointed map
$\Phi_s \colon \D_s^{\glue} \to (\Sigma U_N) \sm V_N$ whose image is the union
on the right-hand side of \eqref{eq:join}.

Conversely, any nonbasepoint point $(t, [p; \bar{u}], [q; \bar{v}])$ in that
union has unique normal-form representatives on each side with strictly
positive weights and no equal consecutive tagged entries. Concatenating
$p$ and $q$ with weights $(t\bar{u}, (1-t)\bar{v})$ yields a well-defined
point of $\D_s^{\glue}$ (since the length criterion above holds independently
of which $(n,i)$ witnesses membership in the union), which is the unique
preimage under $\Phi_s$. Since $\D_s^{\glue}$ is compact and
$(\Sigma U_N)\sm V_N$ is Hausdorff, $\Phi_s$ is a homeomorphism onto its
image. The same coordinate formula defines $\Phi_s$ for all $0 \leq s \leq N$,
so the homeomorphisms commute with the inclusions. Finally, since $A_i(n)$ and
$B_{\alpha(i)}(s-n)$ are CW subcomplexes of $U_N$ and $V_N$, each term
$(\Sigma A_i(n))\sm B_{\alpha(i)}(s-n)$ is a CW subcomplex of
$(\Sigma U_N)\sm V_N$.
\end{proof}

\begin{example}\label{ex:sphere}
Glue two triangles $G = \{0,1,x\}$ and $H = \{0,1,y\}$ along $K = 01$ with
matching labels ($\alpha = \id$), and take the word $GH$ at length $s = 2$.
Because every admissible left tuple contains $x$ (which is at distance $1$
from both $0$ and $1$) and every admissible right tuple contains $y$, we have
$a_i(p) \geq 1$ and $b_i(q) \geq 1$. Hence the only nontrivial terms in
\eqref{eq:join} occur at $n = 1$.

For each $i \in \{0,1\}$, the nondegenerate nonbasepoint simplices of $A_i(1)$
are the $0$-simplex $[x]$ and the $1$-simplex $[x,i]$ (whose face $[i]$
collapses to $\pt$), so $A_i(1)$ is a closed interval joining $[x]$ to $\pt$.
Thus $A_0(1) \cap A_1(1) = \{\pt, [x]\}$, and similarly
$B_0(1) \cap B_1(1) = \{\pt, [y]\}$. Proposition~\ref{prop:join} therefore
expresses $\D_2^{\glue}$ as the union of two contractible subcomplexes
$(\Sigma A_0(1))\sm B_0(1)$ and $(\Sigma A_1(1))\sm B_1(1)$ meeting along
\[
  \Sigma\bigl(\{\pt,[x]\}\bigr) \sm \{\pt,[y]\} \;\cong\; S^1.
\]
The union of two contractible subcomplexes along a circle is homotopy
equivalent to $\Sigma S^1 \cong S^2$ (as recalled in Section~\ref{sec:switch}).
Here $\D_1^{\glue} = \pt$, so $\T_2^{\glue} = \D_2^{\glue} \simeq S^2$. Under
the tag-forgetting equivalence $e\colon \T_2^{\glue} \to \M_2(X;GH)$, the two
nondegenerate $2$-simplices $[x,0,y]$ and $[x,1,y]$ meet along the common edge
$[x,y]$ with all other edges collapsed to $\pt$, and their difference
$[x,0,y] - [x,1,y]$ represents a fundamental class in $\MH_{2,2}(X;\Z)$.
\end{example}

\section{Exchanging two contractible subcomplexes}\label{sec:switch}

To swap the gluing at a single cut in the join decomposition~\eqref{eq:join},
we need to interchange $\Sigma A_0(n)$ and $\Sigma A_1(n)$ simultaneously for
all $n \leq N$ by a single map so that the comparison respects the filtration
by length. In this section we prove the general topological lemma that makes
this possible.

\subsection{Standard gluing facts for finite CW complexes}
All spaces in this section are finite pointed CW complexes with $0$-cell
basepoints. Recall three standard facts from algebraic topology:
\begin{itemize}
\item Every CW pair $(P,C)$ has the homotopy extension property
  \cite[Proposition~0.16]{Ha}. When $\pt \in C$ and a homotopy on $C$ fixes
  $\pt$, any extension to $P$ automatically fixes $\pt$ as well.
\item Collapsing a contractible subcomplex of a CW complex is a homotopy
  equivalence \cite[Proposition~0.17]{Ha}.
\item A pointed map between pointed CW complexes that is a homotopy
  equivalence is automatically a pointed homotopy equivalence
  \cite[Proposition~0.19]{Ha}.
\end{itemize}

Given two subcomplexes $P_0, P_1$ of a finite pointed CW complex with
intersection $C = P_0 \cap P_1$ containing $\pt$, form the \emph{reduced
double mapping cylinder}
\begin{equation}\label{eq:cyl}
  T = \bigl(P_0 \cup_{C \times \{0\}} (C \times \I)
            \cup_{C \times \{1\}} P_1\bigr) \big/ (\{\pt\} \times \I),
\end{equation}
which inserts a reduced cylinder between the two copies of $C$. It satisfies
two elementary properties:
\begin{enumerate}
\item The projection $\pi \colon T \to P_0 \cup P_1$ collapsing each interval
  $\{c\}\times\I$ to $c$ is a pointed homotopy equivalence.
\item If $P_0$ and $P_1$ are pointed contractible, then the quotient map
  $\rho \colon T \to S^1 \sm C$ collapsing the subcomplex $P_0 \vee P_1$ to
  $\pt$ is also a pointed homotopy equivalence.
\end{enumerate}
Indeed, for~(1), start with the inclusions $P_i \hookrightarrow T$ and slide
the two ends of $C \times \I$ to the midpoint $1/2$ via
$(c,i) \mapsto (c, (1-u)i + u/2)$ for $u \in \I$. Extending these homotopies
over $P_0$ and $P_1$ gives at $u = 1$ a map $j \colon P_0 \cup P_1 \to T$.
Composing the extended homotopies with $\pi$ yields a pointed homotopy
$\id \simeq \pi j$, while combining them on $T$ with
$(c,t) \mapsto (c, (1-u)t + u/2)$ on the cylinder yields a pointed homotopy
$\id \simeq j\pi$. For~(2), the disjoint inclusions of $P_0$ and $P_1$ in $T$
meet only at $\pt$, forming the contractible subcomplex $P_0 \vee P_1$;
collapsing it gives $S^1 \sm C$ by a pointed homotopy equivalence.

We also record the following standard form of the gluing lemma.

\begin{lemma}\label{lem:glue}
Let $f \colon P \to P'$ be a pointed map between finite pointed CW complexes,
and let $\{P_\lambda\}_{\lambda \in \Lambda}$ and
$\{P'_\lambda\}_{\lambda \in \Lambda}$ be finite covers of $P$ and $P'$ by
pointed subcomplexes with the same index set $\Lambda$ such that
$f(P_\lambda) \subseteq P'_\lambda$ for all $\lambda \in \Lambda$. If $f$
induces a homotopy equivalence
$\bigcap_{\lambda \in J} P_\lambda \to \bigcap_{\lambda \in J} P'_\lambda$
for every nonempty subset $J \subseteq \Lambda$, then $f$ is a pointed
homotopy equivalence. Moreover, a map of finite CW pairs $(P,C) \to (P',C')$
that is a homotopy equivalence on both $P \to P'$ and $C \to C'$ induces a
pointed homotopy equivalence $P/C \to P'/C'$.
\end{lemma}

\begin{proof}
For a two-element cover $P = P_0 \cup P_1$ with $C = P_0 \cap P_1$, a map of
diagrams $(P_0 \leftarrow C \to P_1) \to (P'_0 \leftarrow C' \to P'_1)$ that
is a homotopy equivalence on all three spaces induces a homotopy equivalence on
the unreduced double mapping cylinders \cite[Proposition~4G.1]{Ha}. Collapsing
the contractible basepoint intervals $\{\pt\}\times\I$ preserves this property,
and projecting by $\pi$ shows that $f \colon P_0 \cup P_1 \to P'_0 \cup P'_1$
is a homotopy equivalence (hence a pointed homotopy equivalence by
\cite[Proposition~0.19]{Ha}). For $|\Lambda| > 2$, write $P$ as the union of
one member $P_{\lambda_0}$ and the union $Q$ of the remaining members. Since
$P_{\lambda_0} \cap Q$ is covered by the intersections
$P_{\lambda_0} \cap P_\lambda$ ($\lambda \neq \lambda_0$), induction applies
both to $Q$ and to $P_{\lambda_0} \cap Q$, and the two-piece case finishes the
step.

For the quotient assertion, apply \cite[Proposition~4G.1]{Ha} to the diagram
$P \leftarrow C \to \pt$: its double mapping cylinder is the mapping cone of
$C \hookrightarrow P$, and collapsing the contractible cone on $C$ gives
$P/C$ by a homotopy equivalence, which is pointed by
\cite[Proposition~0.19]{Ha}.
\end{proof}

\subsection{The filtration-compatible reflection}
For any pointed space $W$, let $r \colon \Sigma W \to \Sigma W$ be the
reflection of the reduced suspension coordinate, defined by
$r([t,w]) = [1-t, w]$. Thus $r^n$ is the identity for $n$ even and $r$ for $n$
odd.

\begin{lemma}\label{lem:switch}
Let $A_0(n), A_1(n)$ ($0 \leq n \leq N$) be pointed contractible subcomplexes
of a common finite pointed CW complex. Set $I_n = A_0(n) \cap A_1(n)$ and
$U_n = A_0(n) \cup A_1(n)$, with $U_{-1} = \pt$, and suppose that
$U_{n-1} \subseteq I_n$ for every $0 \leq n \leq N$. Then there exists a
single pointed map $F \colon \Sigma U_N \to \Sigma U_N$ such that, for every
$0 \leq n \leq N$ and $i \in \{0,1\}$,
\begin{align}
  F(\Sigma A_i(n)) &\subseteq \Sigma A_{1-i}(n), \label{eq:exchange}\\
  F|_{\Sigma I_n} &\simeq r^n, \qquad
  F|_{\Sigma U_n} \simeq r^{n+1}, \label{eq:sign}
\end{align}
where the homotopies in \eqref{eq:sign} are pointed homotopies taking place
within $\Sigma I_n$ and $\Sigma U_n$, respectively.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex, every node/.style={font=\small}]
 \node (prev) at (0,0) {$\Sigma U_{n-1}$};
 \node (in) at (2.35,0) {$\Sigma I_n$};
 \node[inkblue] (top) at (4.65,.75) {$\Sigma A_0(n)$};
 \node[ochre] (bot) at (4.65,-.75) {$\Sigma A_1(n)$};
 \node (out) at (7,0) {$\Sigma U_n$};
 \node (next) at (9.4,0) {$\Sigma I_{n+1}$};
 \draw[->] (prev)--(in);
 \draw[->] (in)--(top);
 \draw[->] (in)--(bot);
 \draw[->] (top)--(out);
 \draw[->] (bot)--(out);
 \draw[->] (out)--(next);
 \draw[<->,dashed] (top)--(bot);
 \node[anchor=north] at (0,-.28) {$r^n$};
 \node[anchor=north] at (2.35,-.28) {$r^n$};
 \node[anchor=north] at (7,-.28) {$r^{n+1}$};
 \node[anchor=north] at (9.4,-.28) {$r^{n+1}$};
\end{tikzpicture}
\caption{One inductive step in the construction of $F$ in
Lemma~\ref{lem:switch}. Solid arrows are inclusions of subcomplexes, the
dashed arrow indicates the exchange of the two contractible pieces, and the
bottom labels record the pointed homotopy class of $F$ on each
stage.}\label{fig:exchange}
\end{figure}

\begin{proof}
We construct $F$ inductively along the filtration
$\pt = \Sigma U_{-1} \subseteq \Sigma U_0 \subseteq \cdots \subseteq \Sigma U_N$
illustrated in Figure~\ref{fig:exchange}. At stage $-1$ there is nothing to
choose since $\Sigma U_{-1} = \pt$. Fix $n \in \{0,\ldots,N\}$ and assume that
$F$ has already been defined on $\Sigma U_{n-1}$ so that
$F|_{\Sigma U_{n-1}} \simeq r^n$ inside $\Sigma U_{n-1}$.

\smallskip\noindent
\emph{Step 1. Extending to the intersection $\Sigma I_n$.}
Consider the map $r^n \colon \Sigma I_n \to \Sigma I_n$. Its restriction to
the subcomplex $\Sigma U_{n-1} \subseteq \Sigma I_n$ is pointed homotopic in
$\Sigma U_{n-1}$ (and hence in $\Sigma I_n$) to $F|_{\Sigma U_{n-1}}$. By the
homotopy extension property for the CW pair $(\Sigma I_n, \Sigma U_{n-1})$,
this homotopy extends to a pointed homotopy on $\Sigma I_n$ starting at $r^n$.
Its endpoint is a pointed map $g \colon \Sigma I_n \to \Sigma I_n$ satisfying
\[
  g \simeq r^n \text{ in } \Sigma I_n
  \qquad\text{and}\qquad
  g|_{\Sigma U_{n-1}} = F|_{\Sigma U_{n-1}}.
\]
Because the agreement on $\Sigma U_{n-1}$ is strict equality rather than
merely up to homotopy, all choices made at earlier stages are preserved.

\smallskip\noindent
\emph{Step 2. Extending over the two contractible pieces.}
Abbreviate $P_i = \Sigma A_i(n)$, $C = \Sigma I_n$, and $P = \Sigma U_n$.
Using the unique representatives $[t,w]$ of nonbasepoint points in a reduced
suspension, we see that $P_0$ and $P_1$ are subcomplexes of $P$ with
$P = P_0 \cup P_1$ and $C = P_0 \cap P_1$. Since $A_{1-i}(n)$ is pointed
contractible, so is $P_{1-i} = \Sigma A_{1-i}(n)$. Thus the composite
$C \xrightarrow{\,g\,} C \hookrightarrow P_{1-i}$ is pointed nullhomotopic.
Starting from the constant map $P_i \to \{\pt\} \subset P_{1-i}$ and applying
the homotopy extension property to the pair $(P_i, C)$, we obtain a pointed
map $f_i \colon P_i \to P_{1-i}$ extending $g$. Since $f_0$ and $f_1$ agree on
$C = P_0 \cap P_1$, they glue to a pointed map $f \colon P \to P$ satisfying
$f(P_i) \subseteq P_{1-i}$ and $f|_{\Sigma U_{n-1}} = F|_{\Sigma U_{n-1}}$.

\smallskip\noindent
\emph{Step 3. Computing the homotopy class on the union $\Sigma U_n$.}
Form the reduced double mapping cylinder $T$ of $P_0$ and $P_1$ along $C$ as
in \eqref{eq:cyl}. The map $f \colon P \to P$ lifts to a pointed map
$\widehat{f} \colon T \to T$ defined by $f_i \colon P_i \to P_{1-i}$ on $P_i$
and by
\[
  (c, t) \longmapsto (g(c), 1 - t)
\]
on the cylinder $C \times \I$; note that reversing $t$ is forced by the
interchange of $P_0$ and $P_1$, and matches $f_0|_C = g$ at $t=0$ and
$f_1|_C = g$ at $t=1$. Thus we obtain a commutative diagram
\[
\begin{array}{ccccc}
 P & \xleftarrow{\;\pi\;} & T & \xrightarrow{\;\rho\;} & S^1 \sm C \\[2pt]
 {\scriptstyle f}\downarrow & & {\scriptstyle \widehat{f}}\downarrow
   & & \downarrow{\scriptstyle r \sm g} \\[2pt]
 P & \xleftarrow{\;\pi\;} & T & \xrightarrow{\;\rho\;} & S^1 \sm C,
\end{array}
\]
where both horizontal maps are pointed homotopy equivalences and $r$ in the
right column reflects the new circle coordinate supplied by the cylinder.

Writing $C = S^1 \sm I_n$, let $r_1$ and $r_2$ denote reflection of the first
(cylinder) and second (original suspension) circle factors of
$S^1 \sm S^1 \sm I_n$, respectively. Since $g \simeq r_2^n \sm \id_{I_n}$, we
have pointed homotopies
\begin{equation}\label{eq:rotate}
  r \sm g \;\simeq\; r_1 \sm r_2^n \sm \id_{I_n}
          \;\simeq\; \id_{S^1} \sm r_2^{n+1} \sm \id_{I_n}.
\end{equation}
For the second homotopy, identify $S^1 = \I/\{0,1\}$ with the one-point
compactification $\R \cup \{\infty\}$ (taking $\infty$ as basepoint) so that
the reflection $r$ becomes $x \mapsto -x$. On the smash product
$S^1 \sm S^1 \cong \R^2 \cup \{\infty\}$, the maps $r_1 \sm \id_{S^1}$ and
$\id_{S^1} \sm r_2$ are reflections across the two coordinate axes; rotating
the axis of reflection continuously through $\pi/2$ gives a pointed homotopy
$r_1 \sm \id_{S^1} \simeq \id_{S^1} \sm r_2$. Composing with
$\id_{S^1} \sm r_2^n$ and smashing with $\id_{I_n}$ yields~\eqref{eq:rotate}.

Finally, compare $f$ with the map $r^{n+1} \colon P \to P$. Because $r^{n+1}$
acts only on the original suspension coordinate, it maps each $P_i$ into
itself and therefore lifts to a pointed map $\widetilde{r} \colon T \to T$
that leaves the cylinder coordinate $t$ fixed and applies $r^{n+1}$ on $P_0$,
$P_1$, and $C$. On $S^1 \sm C = S^1 \sm S^1 \sm I_n$, this lift induces
precisely the rightmost map $\id_{S^1} \sm r_2^{n+1} \sm \id_{I_n}$ of
\eqref{eq:rotate}. Therefore
\[
  \rho \circ \widehat{f} = (r \sm g) \circ \rho
  \;\simeq\; (\id_{S^1} \sm r^{n+1}|_C) \circ \rho
  = \rho \circ \widetilde{r}.
\]
Since $\rho$ is a pointed homotopy equivalence, it follows that
$\widehat{f} \simeq \widetilde{r}$, and hence
$f \circ \pi = \pi \circ \widehat{f} \simeq \pi \circ \widetilde{r} =
r^{n+1} \circ \pi$. Because $\pi$ is also a pointed homotopy equivalence, we
conclude that $f \simeq r^{n+1}$ in $P = \Sigma U_n$. Setting $F = f$ on
$\Sigma U_n$ completes the induction.
\end{proof}

\section{Changing the identifications and proof of Theorem~\ref{thm:main}}\label{sec:finish}

We now combine the join decomposition of Section~\ref{sec:join} with
Lemma~\ref{lem:switch} to vary the edge identifications one cut at a time.

\begin{proposition}\label{prop:flip}
For a fixed alternating word $\Slist = S_1\cdots S_m$ ($m \geq 2$) and length
$\ell \geq 1$, the pointed homotopy type of $\T_\ell^{\glue}$ is independent
of the choice of edge identifications $\glue = (\alpha_1,\ldots,\alpha_{m-1})$.
\end{proposition}

\begin{proof}
It suffices to compare $\glue$ with the list $\glue'$ obtained by replacing a
single entry $\alpha = \alpha_j$ with $\alpha' = \alpha \circ \sigma$ while
leaving all other entries unchanged. As noted in Section~\ref{sec:join}, the
spaces $A_i(n)$, $B_i(n)$, $U_\ell$, and $V_\ell$ do not depend on $\alpha$.
By Lemma~\ref{lem:arms}, the subcomplexes $A_i(n) \subseteq U_\ell$ satisfy
the hypotheses of Lemma~\ref{lem:switch} for $N = \ell$, yielding a pointed
map $F \colon \Sigma U_\ell \to \Sigma U_\ell$ satisfying \eqref{eq:exchange}
and \eqref{eq:sign}. Consider the pointed self-map
\[
  \Phi = F \sm \id_{V_\ell} \colon
  (\Sigma U_\ell) \sm V_\ell \longrightarrow (\Sigma U_\ell) \sm V_\ell.
\]

Fix $s \in \{0,\ldots,\ell\}$. Using Proposition~\ref{prop:join}, view
$\D_s^{\glue}$ and $\D_s^{\glue'}$ as subcomplexes of $(\Sigma U_\ell)\sm V_\ell$
covered by subcomplexes indexed by $\Lambda_s = \{0,\ldots,s\} \times \{0,1\}$:
for each $(n,i) \in \Lambda_s$, set
\[
  P_{n,i} = (\Sigma A_i(n)) \sm B_{\alpha(i)}(s-n), \qquad
  P'_{n,i} = (\Sigma A_{1-i}(n)) \sm B_{\alpha'(1-i)}(s-n).
\]
Since $\alpha'(1-i) = \alpha(\sigma(1-i)) = \alpha(i)$, the right factors of
$P_{n,i}$ and $P'_{n,i}$ are identical, and property \eqref{eq:exchange} gives
$\Phi(P_{n,i}) \subseteq P'_{n,i}$. Hence $\Phi$ restricts to a pointed map
$\Phi_s \colon \D_s^{\glue} \to \D_s^{\glue'}$.

To verify the hypotheses of Lemma~\ref{lem:glue}, let $J \subseteq \Lambda_s$
be any nonempty subset. Inspecting nonbasepoint points shows that the
corresponding intersections in the source and target are
\[
  \bigcap_{(n,i) \in J} P_{n,i}
  = \Bigl(\bigcap_{(n,i) \in J} \Sigma A_i(n)\Bigr) \sm W_J,
  \qquad
  \bigcap_{(n,i) \in J} P'_{n,i}
  = \Bigl(\bigcap_{(n,i) \in J} \Sigma A_{1-i}(n)\Bigr) \sm W_J,
\]
where $W_J = \bigcap_{(n,i) \in J} B_{\alpha(i)}(s-n)$ is the same subcomplex
on both sides. Let $n_0 = \min\{n \mid (n,i) \in J\}$. For every $n > n_0$,
iterating the inclusions~\eqref{eq:interleave} yields
$U_{n_0} \subseteq I_n \subseteq A_0(n) \cap A_1(n)$, so terms with $n > n_0$
do not shrink the left intersection. Only two cases remain:
\begin{itemize}
\item If $J$ contains only one pair $(n_0, i)$ at level $n_0$, then $\Phi$
  maps the left factor $\Sigma A_i(n_0)$ into $\Sigma A_{1-i}(n_0)$; since
  both spaces are pointed contractible, this restriction is a pointed homotopy
  equivalence.
\item If $J$ contains both $(n_0, 0)$ and $(n_0, 1)$, then the left factor on
  both sides is $\Sigma I_{n_0}$, on which $F$ is pointed homotopic to the
  homeomorphism $r^{n_0}$ by~\eqref{eq:sign}, and hence is again a pointed
  homotopy equivalence.
\end{itemize}
Smashing a pointed homotopy equivalence with $\id_{W_J}$ preserves the
property of being a pointed homotopy equivalence. Lemma~\ref{lem:glue}
therefore implies that $\Phi_s \colon \D_s^{\glue} \to \D_s^{\glue'}$ is a
pointed homotopy equivalence for every $0 \leq s \leq \ell$.

Taking $s = \ell - 1$ and $s = \ell$, the compatibility in
Proposition~\ref{prop:join} produces a commutative diagram of pointed maps
\[
\begin{array}{ccc}
  \D_{\ell-1}^{\glue} & \lhook\joinrel\longrightarrow & \D_\ell^{\glue} \\[2pt]
  {\scriptstyle \Phi_{\ell-1}}\downarrow{\scriptstyle\,\simeq} & &
    {\scriptstyle \Phi_\ell}\downarrow{\scriptstyle\,\simeq} \\[2pt]
  \D_{\ell-1}^{\glue'} & \lhook\joinrel\longrightarrow & \D_\ell^{\glue'}.
\end{array}
\]
By the quotient assertion of Lemma~\ref{lem:glue}, $\Phi_\ell$ induces a
pointed homotopy equivalence
$\T_\ell^{\glue} = \D_\ell^{\glue}/\D_{\ell-1}^{\glue} \xrightarrow{\,\simeq\,}
 \D_\ell^{\glue'}/\D_{\ell-1}^{\glue'} = \T_\ell^{\glue'}$.
Repeating this step for each cut index $j$ where two lists differ completes
the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
As explained in Section~\ref{sec:tuples}, we may assume that $G$ and $H$ are
connected and $\ell \geq 1$. For every alternating word $\Slist$ of length
$m \geq 2$, Propositions~\ref{prop:erase} and~\ref{prop:flip} provide a zigzag
of pointed homotopy equivalences
\[
  \M_\ell(X;\Slist)
  \;\xleftarrow[\;\simeq\;]{\;e\;}\; \T_\ell^{\glue_X}
  \;\simeq\; \T_\ell^{\glue_Y}
  \;\xrightarrow[\;\simeq\;]{\;e\;}\; \M_\ell(Y;\Slist).
\]
Combined with the canonical pointed homeomorphisms for the words $\varnothing$,
$G$, and $H$, taking the pointed wedge sum over all words via
Lemma~\ref{lem:word} yields a pointed homotopy equivalence
$\M_\ell(X) \simeq \M_\ell(Y)$. Passing to reduced homology gives
$\MH_{k,\ell}(X;A) \cong \MH_{k,\ell}(Y;A)$ for all $k,\ell \geq 0$ and any
abelian group $A$.
\end{proof}

\begin{remark}\label{rem:suspension-endpoints}
Two features of the proof are worth emphasizing. First, although
Lemma~\ref{lem:switch} relies on a suspension coordinate to absorb the
reflection coming from exchanging two contractible pieces, that suspension
coordinate is already built into $\D_s^{\glue}$ by the simplicial join in
Proposition~\ref{prop:join}. Thus Theorem~\ref{thm:main} gives a pointed
homotopy equivalence $\M_\ell(X) \simeq \M_\ell(Y)$ without any further
suspension. Second, our equivalence preserves each visit-word summand
$\M_\ell(Z;\Slist)$. Individual fixed-endpoint summands can change, as
the pair $(1,v)$ in Figure~\ref{fig:diamonds} shows at length~$1$.
\end{remark}

\section{Failure of invariance for sycamore twists}\label{sec:triangle}

\subsection{Sycamore twists and the obstruction beyond edges}
Before presenting our counterexample, we recall Roff's definition of a
sycamore twist \cite[Definitions~2.8, 2.9, 3.2, and~3.3]{R}. Let $G$, $H$, and $K$ be
finite simple graphs equipped with induced subgraph inclusions
$G \hookleftarrow K \hookrightarrow H$, and let $\alpha \colon K \to K$ be a
graph isomorphism. Identifying $K$ in $G \sqcup H$ via $\id_K$ yields a graph
$X$, and identifying it via $\alpha$ yields a graph $Y$ (keeping a single
copy of each identified edge). This construction $(G,H,K,\alpha)$ is called a
\emph{sycamore twist} if both of the following conditions hold.
\begin{enumerate}
\item $K$ is \emph{convex} in both $X$ and $Y$ in Roff's terminology,
  meaning that $d_X(k,k')=d_K(k,k')=d_Y(k,k')$ for all $k,k'\in K$.
\item Every vertex $h \in H \setminus K$ either \emph{projects} to $K$
  or satisfies
  $d_H(h,k) = d_H(h,\alpha(k))$ for all $k \in K$.
\end{enumerate}
Here $h$ projects to $K$ if there exists $k_0 \in K$ with
$d_H(h,k_0)<\infty$ such that
$d_H(h,k)=d_H(h,k_0)+d_K(k_0,k)$ for all $k\in K$.

Every Whitney twist along an edge is a sycamore twist (for each vertex
$h \in H \setminus K$, the distances $d_H(h,0)$ and $d_H(h,1)$ either agree or
differ by $1$, in which case $h$ projects to the nearer endpoint). Roff proved
that $\Mag(X) = \Mag(Y)$ whenever $X$ and $Y$ differ by a sycamore twist
\cite[Theorem~6.5]{R}.

For an edge, exchanging the two endpoints preserves the single intersection
$I_n$. For a triangle $K=\{0,1,2\}$, the same argument for the transposition
$(1\;2)$ would need to compare the suspensions of $A_0(n)\cap A_1(n)$
and $A_0(n)\cap A_2(n)$. These can differ even for $n=1$ and a single
left block. In this case $A_i(1)\cap A_j(1)$ for $i\ne j$ consists of
the basepoint and the common exterior neighbors of $i$ and $j$.
Indeed, a tuple with a positive step would have to end at both $i$ and $j$.
In the graph $G$ of Table~\ref{tab:triangle}, $0$ and $1$ have the common
exterior neighbor $p$, whereas $0$ and $2$ have none. The two suspensions
are therefore a circle and a point.

\subsection{A \texorpdfstring{$12$}{12}-vertex counterexample}
Let $K$ be the complete graph on $\{0,1,2\}$. For each two-element subset
$B \in \{\{0,1\}, \{0,2\}\}$, construct a $12$-vertex simple graph $Z_B$ by
gluing a $7$-vertex graph $G$ and an $8$-vertex graph $H_B$ along $K$ using
the additional vertices and edges listed in Table~\ref{tab:triangle} and
depicted in Figure~\ref{fig:triangle}. Write $Z_{01} = Z_{\{0,1\}}$ and
$Z_{02} = Z_{\{0,2\}}$.

\begin{table}[ht]
\centering
\caption{Vertices and edges added to the triangle $K = \{0,1,2\}$ to form the
graphs $G$, $H_B$, and $Z_B = G \cup_K H_B$ for $B \in \{\{0,1\},\{0,2\}\}$.}
\label{tab:triangle}
\begin{tabular}{@{}llll@{}}
\toprule
Subgraph & Exterior vertices & Edges & Indices \\
\midrule
$G$   & $l_0, l_1, p, x$      & $i l_i,\; l_i x,\; l_i p,\; ip$ & $i \in \{0,1\}$ \\
$H_B$ & $r_0, r_1, r_2, q, y$ & $j r_j,\; r_j y,\; jq$          & $j \in \{0,1,2\}$ \\
      &                       & $q r_j$                         & $j \in B$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.90cm,y=0.94cm,line width=.62pt,
    dot/.style={circle,fill=black,inner sep=1.45pt},
    shared/.style={circle,draw=black,fill=white,inner sep=1.9pt},
    every label/.style={font=\small}]
  \foreach \xshift/\extra/\gname in {0/r1/Z_{01}, 6.95/r2/Z_{02}}{
    \begin{scope}[shift={(\xshift,0)}]
      \coordinate (k0) at (0, 1.15);
      \coordinate (k1) at (0, 0);
      \coordinate (k2) at (0.58, -1.15);

      \coordinate (l0) at (-1.55, 1.15);
      \coordinate (l1) at (-1.55, 0);
      \coordinate (p)  at (-0.78, 0.575);
      \coordinate (x)  at (-2.45, 0.575);

      \coordinate (q)  at (1.15, 0.54);
      \coordinate (r0) at (2.15, 1.15);
      \coordinate (r1) at (2.15, 0);
      \coordinate (r2) at (2.15, -1.15);
      \coordinate (y)  at (3.05, 0);

      \draw[inkblue] (k0)--(l0)--(x)--(l1)--(k1);
      \draw[inkblue] (k0)--(p)--(l0) (k1)--(p)--(l1);

      \draw[ochre] (k0)--(r0)--(y) (k1)--(r1)--(y) (k2)--(r2)--(y);
      \draw[ochre] (k0)--(q) (k1)--(q) (k2)--(q);
      \draw[ochre] (q)--(r0);
      \draw[forest,line width=1.1pt] (q)--(\extra);

      \draw[line width=1.2pt] (k0)--(k1)--(k2)--(k0);

      \node[shared,label=above:{$0$}] at (k0) {};
      \node[shared,label=below left:{$1$}] at (k1) {};
      \node[shared,label=below:{$2$}] at (k2) {};

      \node[dot,label=above:{$l_0$}] at (l0) {};
      \node[dot,label=below:{$l_1$}] at (l1) {};
      \node[dot,label=above:{$p$}] at (p) {};
      \node[dot,label=left:{$x$}] at (x) {};

      \node[dot,label=above:{$q$}] at (q) {};
      \node[dot,label=above:{$r_0$}] at (r0) {};
      \node[dot,label=below:{$r_1$}] at (r1) {};
      \node[dot,label=below:{$r_2$}] at (r2) {};
      \node[dot,label=right:{$y$}] at (y) {};

      \node at (0.3,-2.02) {$\gname$};
    \end{scope}
  }
\end{tikzpicture}
\caption{The $12$-vertex graphs $Z_{01}$ and $Z_{02}$ glued along the
triangle $K = \{0,1,2\}$. They differ only in the highlighted edge: $qr_1$ in
$Z_{01}$ versus $qr_2$ in $Z_{02}$.}\label{fig:triangle}
\end{figure}

\begin{proposition}\label{prop:sycamore-check}
The graphs $Z_{01}$ and $Z_{02}$ differ by a sycamore twist along the triangle
$K$, and hence $\Mag(Z_{01}) = \Mag(Z_{02})$.
\end{proposition}

\begin{proof}
Starting from $Z_{01} = G \cup_K H_{\{0,1\}}$, glue $H_{\{0,1\}}$ to $G$ via
the transposition $\alpha = (1\;2)$ of $K$. Relabeling $r_1$ and $r_2$ in
$H_{\{0,1\}}$ turns the edge $qr_1$ into $qr_2$ while preserving all other
incidences, producing $Z_{02}$. Since $K$ is a complete graph, every pair of
distinct vertices in $K$ is joined by an edge, so $K$ is automatically convex
in both $Z_{01}$ and $Z_{02}$. In $H_{\{0,1\}}$, each vertex $r_j$
($j \in \{0,1,2\}$) has distance $1$ to $j$ and distance $2$ to the other two
vertices of $K$, so $r_j$ projects to $j \in K$. The remaining exterior
vertices $q$ and $y$ satisfy $d_{H_{\{0,1\}}}(q,k) = 1$ and
$d_{H_{\{0,1\}}}(y,k) = 2$ for all $k \in K$, so their distances to $K$ are
invariant under $\alpha$. Thus $(G, H_{\{0,1\}}, K, \alpha)$ is a sycamore
twist, and $\Mag(Z_{01}) = \Mag(Z_{02})$ by \cite[Theorem~6.5]{R}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counterexample}]
By Proposition~\ref{prop:sycamore-check}, $Z_{01}$ and $Z_{02}$ differ by a
sycamore twist along the triangle $K$ and have the same magnitude. Computing
the integral magnitude chain complex $C_* = \MC_{*,5}(Z_B)$ in degrees
$k = 2, 3, 4$ via \eqref{eq:boundary} yields the ranks summarized in
Table~\ref{tab:ranks}. Integer column reduction of $\partial_3$ and
$\partial_4$ encounters only unit pivots ($\pm1$). In particular, the
reduced nonzero columns of $\partial_4$ extend to a basis of $C_3$ by
adjoining the standard vectors in the nonpivot rows. Thus
$C_3/\operatorname{im}\partial_4$ is free abelian, as is its subgroup
$\ker\partial_3/\operatorname{im}\partial_4$. Subtracting the two
differential ranks from the rank of $C_3$ gives
\[
  \MH_{3,5}(Z_{01};\Z) \cong \Z^{14},
  \qquad
  \MH_{3,5}(Z_{02};\Z) \cong \Z^{12}.
\]
Among the summands of $\MH_{3,5}$ indexed by ordered pairs of endpoints,
only those for $(x,y)$ and $(y,x)$ change rank. Each drops from $2$ in
$Z_{01}$ to $1$ in $Z_{02}$. In particular,
$\M_5(Z_{01}) \not\simeq \M_5(Z_{02})$.
\end{proof}

\subsection*{Reproducing the calculations}
From the archive root, run
\texttt{python3 anc/check\_triangle.py} to reproduce Table~\ref{tab:ranks}
and verify $\partial_3\partial_4=0$ and the unit pivots. The script also
computes the ranks for all ordered pairs of endpoints. The optional command
\texttt{python3 anc/check\_cuts.py} tests the cut conventions of
Sections~\ref{sec:tuples}--\ref{sec:join} on two gluings of a diamond
and a pentagon with a leaf. Both scripts use only the Python~3 standard
library and should be run with assertions enabled.

\begin{table}[ht]
\centering
\caption{Chain-group and differential ranks over $\Z$ at length $\ell = 5$ for
$Z_{01}$ and $Z_{02}$, shown both for the full complex and for the summand
with endpoints $(x,y)$.}\label{tab:ranks}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Graph & Endpoints & $\operatorname{rank} C_2$ & $\operatorname{rank} C_3$
  & $\operatorname{rank} C_4$ & $\operatorname{rank}\partial_3$
  & $\operatorname{rank}\partial_4$ & $\operatorname{rank}\MH_{3,5}$ \\
\midrule
$Z_{01}$ & all   & 246 & 4120 & 14236 & 246 & 3860 & 14 \\
$Z_{02}$ & all   & 246 & 4132 & 14056 & 246 & 3874 & 12 \\
$Z_{01}$ & $(x,y)$ & 4 & 29   & 36    & 4   & 23   & 2  \\
$Z_{02}$ & $(x,y)$ & 4 & 29   & 36    & 4   & 24   & 1  \\
\bottomrule
\end{tabular}
\end{table}

\end{document}